\documentclass[10pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{geometry}
\usepackage[colorlinks=true, linkcolor=blue, backref=page, urlcolor=cyan, citecolor=red]{hyperref}

\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{%
	\ifcase #1 (Not cited.)%
	\or        (Cited on page~#2.)%
	\else      (Cited on pages~#2.)%
	\fi}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\title[Exclusion of Landau--Siegel zeros]{On the exclusion of Landau--Siegel zeros for $L$-functions of quadratic Hecke characters}
\author{Ramdin Mawia}
\address{Indian Statistical Institute, Bangalore Centre, 8th Mile, Mysore Road, RVCE Post, Bangalore - 560059, Karnataka, India.}


\date{}

\begin{document}
	
	\begin{abstract}
		The recent proof by OpenAI that Dirichlet $L$-functions have no Landau--Siegel zeros, in the form given by Ben Green, rests on comparing the archimedean and non-archimedean sizes of a single nonzero integer. Continuing our earlier algebraic formulation of this argument, we carry it over to a quadratic extension $L/K$ of number fields. We show that the prime ideals of $K$ that are inert in $L$ carry at most about half of the total prime mass, uniformly in $K$, and deduce that the $L$-function of the associated quadratic character has no real zero within $c/(n\log|\Delta_L|)$ of $1$, where $n = [K:\mathbb{Q}]$ and $c > 0$ is an absolute constant. The factor $n$ can be dropped when the root discriminant of $L$ is large. The main new ingredient is a choice of evaluation points adapted to the successive minima of $\mathcal{O}_L$. The argument is independent of the recently announced proofs of the Extended Riemann Hypothesis, and uses only classical facts about the zeros of Dedekind zeta functions, in addition to the OpenAI argument.
	\end{abstract}

	\maketitle

	\section{Introduction}
	
	A \emph{Landau--Siegel zero}, or \emph{exceptional zero}, of a Dirichlet $L$-function $L(s, \chi)$ associated to a primitive real character $\chi$ of conductor $q$ is a hypothetical real zero $\beta < 1$ violating the classical zero-free region $\beta \le 1 - c/\log q$. Such zeros resisted exclusion for over a century because the classical de la Vall\'ee Poussin positivity argument breaks down when $\chi$ is quadratic: since $\chi^2$ is principal, the pole of $L(s, \chi^2)$ at $s = 1$ offsets the repulsion that otherwise rules out zeros near $s = 1$. Consequently, the strongest general bound remained Siegel's theorem $1 - \beta \gg_\varepsilon q^{-\varepsilon}$, which is both ineffective and far weaker than the logarithmic scale $1/\log q$. This long-standing impasse was broken in October 2026 by OpenAI~\cite{openai2026siegel}, who established the uniform exclusion of Landau--Siegel zeros over $\mathbb{Q}$ via an auxiliary-polynomial method comparing archimedean and $p$-adic sizes of a nonzero integer invariant. Detailed accounts, simplifications, and conceptual reformulations quickly followed from Banks~\cite{banks2026siegel}, Kerr~\cite{kerr2026siegel}, Green~\cite{green2026siegel}, Tao~\cite{tao2026siegel}, and the author~\cite{mawia2026siegel}, who recast Green's variant in an algebraic setting using the Weil restriction of scalars and a coordinate-free lattice index. Over an arbitrary base number field, Banks~\cite{banks2026basefield} also obtained an effective exclusion of Landau--Siegel zeros for quadratic extensions with an application to the Brauer--Siegel theorem. The arguments of Kerr \cite{kerr2026siegel} have also been generalised to the relative case by Frei and Kai \cite{Frei-Kai}. 
	
	The relative quadratic case is not merely a generalisation of the case of $\mathbb{Q}$: by the classical positivity argument, an exceptional zero of an automorphic $L$-function can only occur when the underlying representation is self-dual, and such zeros are expected to come from quadratic Hecke characters over number fields. For Dedekind zeta functions this is Stark's theorem~\cite{stark1974}, and for cuspidal $L$-functions on $\mathrm{GL}(2)$, and on $\mathrm{GL}(n)$ assuming Langlands functoriality, it is due to Hoffstein and Ramakrishnan~\cite{HoffsteinRamakrishnan}; see also~\cite{GHL,Banks1997} for symmetric squares on $\mathrm{GL}(2)$ and self-dual forms on $\mathrm{GL}(3)$. The $L$-functions of quadratic Hecke characters over number fields thus form the base case to which the general problem is expected to reduce. 
	
	Our aim in this article is to continue the line of thought initiated in \cite{mawia2026siegel}; a detailed comparison with~\cite{banks2026basefield} is given in Remark~\ref{rem:banks}. 
	Extending the argument from $\mathbb{Q}$ to a relative quadratic extension $L/K$ of base degree $n = [K:\mathbb{Q}]$ is not entirely automatic and requires several algebraic and analytic adjustments. On the algebraic side, $\mathcal{O}_L$ need not admit a relative integral basis over $\mathcal{O}_K$ when $K$ has nontrivial class group, so one cannot simply mimic the two-element basis $\{1, \omega\}$ over $\mathcal{O}_K$; moreover, the evaluation points must be taken in a $2n$-dimensional box whose archimedean size must be controlled uniformly across all $2n$ embeddings of $L$ into $\mathbb{C}$, while the Galois--Frobenius congruence must be formulated for arbitrary inert prime ideals $\mathfrak{p}$ of $\mathcal{O}_K$ using the absolute norm $q_{\mathfrak{p}} = \mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p})$. On the analytic side, passing from an upper bound on inert primes to the exclusion of Landau--Siegel zeros is subtler than over $\mathbb{Q}$, because $\zeta_K(s)$ itself could in principle possess a competing real zero near $s = 1$ that depresses the total prime-ideal sum in $K$.
	
	In this note, we resolve these issues within the algebraic framework of~\cite{mawia2026siegel}: we bypass relative bases by choosing linearly independent elements of $\mathcal{O}_L$ that attain its successive minima, take the evaluation points in a box whose side lengths are inversely proportional to these minima, verify injectivity of the jet-evaluation map via a Schwarz--Zippel lemma for such boxes. We then restrict scalars all the way to $\mathbb{Q}$ via $\operatorname{Res}_{L/\mathbb{Q}}(M) \in \mathrm{M}_{2nRS}(\mathbb{Z})$ (as well as its coordinate-free lattice-index counterpart), observing an exact cancellation between the degree $2n$ and the scaling of the box that preserves the leading constant $\frac{1}{2}$ and costs only the field term $\frac{1}{4}\log|\Delta_L|$, by Minkowski's second theorem. Finally, we combine this inert-prime bound with a smoothed explicit formula for $\zeta_K(s)$. The possibility of a competing real zero of $\zeta_K(s)$ is ruled out by the classical fact, going back to Stark~\cite{stark1974}, that $\zeta_L(s) = \zeta_K(s) L(s, \chi_{L/K})$ has at most one real zero close to $s = 1$; the resulting exclusion of Landau--Siegel zeros of $L(s, \chi_{L/K})$ is therefore unconditional and uniform in the base field (Theorem~\ref{thm:exclusion-LK} and Corollary~\ref{cor:uniform}). Its relation to Stark's theorem on zeros coming from quadratic subfields is discussed in Remark~\ref{rem:stark}.

	\subsection*{Relation to the Extended Riemann Hypothesis}
	
	While this note was being prepared, Lean-verified proofs of the Extended Riemann Hypothesis (ERH)
	for Dedekind zeta functions were announced by OpenAI~\cite{openai-erh}
	and by Anthropic~\cite{AlpogeStatements}, in addition to the proof of the GRH \cite{Alpoge} announced earlier. The
	results of this note are, as statements, simple consequences of the ERH. Indeed,
	$L(s, \chi_{L/K})$ is entire and $\zeta_L(s) = \zeta_K(s) L(s, \chi_{L/K})$,
	so every zero of $L(s, \chi_{L/K})$ in the critical strip is a zero of
	$\zeta_L(s)$ and lies on the line $\operatorname{Re}(s) = \frac{1}{2}$. In
	particular, Theorem~\ref{thm:exclusion-LK} and Corollary~\ref{cor:uniform}
	hold in the much stronger form that $L(s, \chi_{L/K})$ has no real zero
	in $(\frac{1}{2}, 1)$, and the explicit formula gives an asymptotic for the
	inert-prime sum of Theorem~\ref{thm:main-LK}, with an error term uniform in
	$L/K$, in place of an upper bound. We nevertheless believe that the present
	approach retains some interest, for three reasons. First, it is logically
	independent of those works, which have yet to be fully digested by the mathematical community. Theorem~\ref{thm:main-LK} is proved without any
	information on the zeros of $L$-functions, by comparing the archimedean and
	non-archimedean sizes of a single nonzero integer, and the deduction of
	Theorem~\ref{thm:exclusion-LK} from it uses only classical tools: the
	Hadamard factorisation, the standard zero-free region, and the fact that
	$\zeta_L(s)$ has at most one real zero close to $s = 1$. The note therefore
	gives a short and self-contained proof of one classical consequence of the
	Extended Riemann Hypothesis. Second, the mechanism is of a different nature.
	It is algebraic rather than analytic, resting on the coincidence of the
	Galois and Frobenius graphs at inert primes, the norm from $L$ to
	$\mathbb{Q}$, and Minkowski's second theorem, and it makes visible where the
	constant $\frac{1}{2}$ and the field term $\frac{1}{4}\log|\Delta_L|$ come
	from. Since the determinant method never refers to zeros, one may hope that
	it remains available in situations where no analogue of the Riemann
	Hypothesis is known. Third, the argument is elementary enough to be
	presented in a graduate course in algebraic number theory, which was the
	original motivation for this note and its predecessor~\cite{mawia2026siegel}.
	
	\subsection*{Organisation of the paper} Although the paper is short, we nevertheless give a brief guide for reading. We recall the quadratic Hecke character attached to $L/K$ in \S\ref{sec:Prel}. The main results are stated in \S\ref{sec:statements}. The auxiliary results, such as Minkowski's result on successive minima, are recalled in \S\ref{sec:aux}. Finally, the proofs of the main results are put together in \S\ref{sec:proof-main} and \S\ref{sec:exclusion}.

	\section{Preliminary concepts}\label{sec:Prel}
	
	Let $L/K$ be a quadratic extension of number fields with nontrivial Galois automorphism $\sigma \in \operatorname{Gal}(L/K)$, base degree $n := [K:\mathbb{Q}]$, rings of integers $\mathcal{O}_K \subset \mathcal{O}_L$, absolute discriminants $\Delta_K, \Delta_L$, and relative discriminant ideal $\mathfrak{d}_{L/K} \subset \mathcal{O}_K$.
	 By global class field theory, $L/K$ determines a canonical primitive quadratic Hecke character $\chi = \chi_{L/K}$ of $K$, which we describe in the following paragraphs; for proofs we refer to~\cite[Ch.~VI--VII]{neukirch1999}.
	
	We first give the adelic description of Hecke characters. Global class field theory furnishes a unique continuous surjective homomorphism, known as the global Artin reciprocity map,
	\[
	\operatorname{Art}_{L/K} : \mathbb{A}_K^\times / K^\times \twoheadrightarrow \operatorname{Gal}(L/K) \cong \{\pm 1\}
	\]
	such that, for every finite place $\mathfrak{p}$ of $K$ unramified in $L/K$ and every $x_{\mathfrak{p}} \in K_{\mathfrak{p}}^\times$, we have
	\[
	\operatorname{Art}_{L/K}(x_{\mathfrak{p}}) = (\mathfrak{p}, L/K)^{v_{\mathfrak{p}}(x_{\mathfrak{p}})}.
	\]
	Here $x_{\mathfrak{p}} \in K_{\mathfrak{p}}^\times$ is viewed as an id\`ele via the standard embedding $K_{\mathfrak{p}}^\times \hookrightarrow \mathbb{A}_K^\times$, and $(\mathfrak{p}, L/K) \in \operatorname{Gal}(L/K)$ denotes the Frobenius automorphism at any prime $\mathfrak{q} \mid \mathfrak{p}$ of $L$. This is independent of the choice of $\mathfrak{q}$ since $\operatorname{Gal}(L/K)$ is abelian. The kernel of $\operatorname{Art}_{L/K}$ is the open norm subgroup $K^\times \mathrm{N}_{L/K}(\mathbb{A}_L^\times) / K^\times$, and uniqueness follows from continuity together with the density of $K^\times \prod'_{\mathfrak{p} \nmid \mathfrak{d}_{L/K}} K_{\mathfrak{p}}^\times$ in $\mathbb{A}_K^\times$ (the restricted product being taken over the finite places of $K$ unramified in $L$), a consequence of weak approximation.
	
	Composing $\operatorname{Art}_{L/K}$ with the unique isomorphism $\operatorname{Gal}(L/K) \xrightarrow{\sim} \{\pm 1\}$ defines the primitive quadratic Hecke character
	\[
	\chi = \chi_{L/K} : \mathbb{A}_K^\times / K^\times \longrightarrow \{\pm 1\}.
	\]
	It decomposes as a product $\chi = \prod_v \chi_v$ over all places $v$ of $K$, where each local component $\chi_v := \chi|_{K_v^\times} : K_v^\times \to \{\pm 1\}$ is the local norm residue character with kernel $\mathrm{N}_{L_w/K_v}(L_w^\times)$ (for any place $w \mid v$ of $L$):
	\begin{itemize}
		\item If $v = \mathfrak{p}$ is a finite place unramified in $L/K$ ($\mathfrak{p} \nmid \mathfrak{d}_{L/K}$), then $\chi_{\mathfrak{p}}$ is unramified, that is to say, it is trivial on $\mathcal{O}_{K_{\mathfrak{p}}}^\times$, and satisfies $\chi_{\mathfrak{p}}(x_{\mathfrak{p}}) = \chi(\mathfrak{p})^{v_{\mathfrak{p}}(x_{\mathfrak{p}})}$, where $\chi(\mathfrak{p}) = 1$ if $\mathfrak{p}$ splits in $L/K$ and $\chi(\mathfrak{p}) = -1$ if $\mathfrak{p}$ is inert in $L/K$.
		\item If $v = \mathfrak{p}$ is a finite place ramified in $L/K$ ($\mathfrak{p} \mid \mathfrak{d}_{L/K}$), then $\chi_{\mathfrak{p}}$ is nontrivial on $\mathcal{O}_{K_{\mathfrak{p}}}^\times$; its local conductor $\mathfrak{p}^{f_{\mathfrak{p}}}$ satisfies $\prod_{\mathfrak{p} \mid \mathfrak{d}_{L/K}} \mathfrak{p}^{f_{\mathfrak{p}}} = \mathfrak{d}_{L/K}$ by the conductor--discriminant formula, and we adopt the standard convention $\chi(\mathfrak{p}) = 0$.
		\item If $v$ is an archimedean place of $K$, then $\chi_v$ is trivial unless $v$ is real and ramifies (becomes complex) in $L$, in which case $\chi_v(x_v) = \operatorname{sgn}(x_v)$ under $K_v \cong \mathbb{R}$.
	\end{itemize}
	
	To describe the conductor of $\chi = \chi_{L/K}$ adelically, consider at each finite place $\mathfrak{p}$ the filtration of the local unit group by the open subgroups $U_{\mathfrak{p}}^{(0)} := \mathcal{O}_{K_{\mathfrak{p}}}^\times$ and $U_{\mathfrak{p}}^{(m)} := 1 + \mathfrak{p}^m \mathcal{O}_{K_{\mathfrak{p}}}$ ($m \ge 1$). By continuity of $\chi_{\mathfrak{p}}$, there is a smallest integer $f_{\mathfrak{p}} \ge 0$ such that $\chi_{\mathfrak{p}}$ is trivial on $U_{\mathfrak{p}}^{(f_{\mathfrak{p}})}$ (equivalently, $U_{\mathfrak{p}}^{(f_{\mathfrak{p}})} \subseteq \mathrm{N}_{L_w/K_{\mathfrak{p}}}(L_w^\times)$), with $f_{\mathfrak{p}} = 0$ for all but finitely many $\mathfrak{p}$. The finite conductor of $\chi$ is the integral ideal $\mathfrak{f}(\chi) := \prod_{\mathfrak{p}} \mathfrak{p}^{f_{\mathfrak{p}}} \subset \mathcal{O}_K$, which, in the special case of quadratic extensions, equals $\mathfrak{d}_{L/K}$ by the conductor--discriminant formula; and the infinite part $\mathfrak{f}_\infty(\chi)$ is the product of the real places $v$ of $K$ at which $\chi_v(-1) = -1$. Equivalently, $\mathfrak{m} = \mathfrak{f}(\chi)\mathfrak{f}_\infty(\chi)$ is the smallest modulus such that $\chi$ is trivial on the open subgroup
	\[
	U(\mathfrak{m})
	:= \prod_{\mathfrak{p} \nmid \mathfrak{f}(\chi)} \mathcal{O}_{K_{\mathfrak{p}}}^\times
	\times \prod_{\mathfrak{p}^{f_{\mathfrak{p}}} \parallel \mathfrak{f}(\chi)} U_{\mathfrak{p}}^{(f_{\mathfrak{p}})}
	\times \prod_{v \mid \mathfrak{f}_\infty(\chi)} \mathbb{R}_{>0}
	\times \prod_{\substack{v \mid \infty \\ v \nmid \mathfrak{f}_\infty(\chi)}} K_v^\times
	\subset \mathbb{A}_K^\times,
	\]
	inducing a primitive character of the ray class group $\mathbb{A}_K^\times / K^\times U(\mathfrak{m}) \cong \mathrm{Cl}_K^{\mathfrak{m}}$. In classical terms, $\mathrm{Cl}_K^{\mathfrak{m}} = I_K(\mathfrak{f}) / P_{K,1}(\mathfrak{m})$, where $I_K(\mathfrak{f})$ is the group of fractional ideals of $K$ coprime to $\mathfrak{f} = \mathfrak{f}(\chi)$ and $P_{K,1}(\mathfrak{m})$ is the subgroup of principal ideals $(\alpha)$ with $\alpha \equiv 1 \pmod{^\times\, \mathfrak{f}}$ and $\alpha$ positive at every real place dividing $\mathfrak{f}_\infty(\chi)$; the character $\chi$ sends the class of each prime ideal $\mathfrak{p} \nmid \mathfrak{d}_{L/K}$ to the image of its Frobenius automorphism in $\{\pm 1\}$.
	
	In the sequel we shall use only the following three facts.
	\begin{enumerate}
		\item For a prime ideal $\mathfrak{p}$ of $\mathcal{O}_K$,
		\[
		\chi(\mathfrak{p}) =
		\begin{cases}
			1  & \text{if } \mathfrak{p} \text{ splits in } L/K, \\
			-1 & \text{if } \mathfrak{p} \text{ is inert in } L/K, \\
			0  & \text{if } \mathfrak{p} \text{ ramifies in } L/K \text{ (i.e., } \mathfrak{p} \mid \mathfrak{d}_{L/K}\text{)}.
		\end{cases}
		\]
		\item The Hecke $L$-function, defined for $\operatorname{Re}(s) > 1$ by the Euler product
		\[
		L(s, \chi) = \prod_{\mathfrak{p}} \bigl(1 - \chi(\mathfrak{p})\,\mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p})^{-s}\bigr)^{-1},
		\]
		extends to an entire function and satisfies $\zeta_L(s) = \zeta_K(s) L(s, \chi)$.
		\item The relation $|\Delta_L| = |\Delta_K|^2\, \mathrm{N}_{K/\mathbb{Q}}(\mathfrak{d}_{L/K})$; in particular $|\Delta_K| \le |\Delta_L|^{1/2}$ and $\mathrm{N}_{K/\mathbb{Q}}(\mathfrak{d}_{L/K}) \le |\Delta_L|$.
	\end{enumerate}
	
	\section{Statement of the main results}\label{sec:statements}
	
	Our first result is the relative analogue of the inert-prime bound of~\cite{openai2026siegel,green2026siegel}.
	
	\begin{theorem}\label{thm:main-LK}
		Let $L/K$ be a quadratic extension of number fields with $n = [K:\mathbb{Q}]$ and associated quadratic Hecke character $\chi = \chi_{L/K}$. Let $C \ge 2$ and $X$ be integers with
		\[
		X \ge |\Delta_L|^{1/2} \qquad\text{and}\qquad X \ge (16nC)^{2n}.
		\]
		Then
		\[
		\sum_{\substack{\mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p}) \le X \\ \chi(\mathfrak{p}) = -1}} \frac{\log \mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p})}{\mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p})}
		\le \left(\frac{1}{2} + O\!\left(\frac{1}{C}\right)\right)\log X + \frac{1}{4}\log|\Delta_L| + O\bigl(n\log(nC)\bigr),
		\]
		where the implied constants are absolute. In particular, if $X = |\Delta_L|^C$ satisfies $X \ge (16nC)^{2n}$, then the left-hand side is at most $\bigl(\frac{1}{2} + O(\frac{1}{C})\bigr)\log X + O\bigl(n\log(nC)\bigr)$.
	\end{theorem}
	
	The parameter $C$ is at our disposal; it balances the term $O(\frac{1}{C})\log X$ against the term $O(n\log(nC))$. The leading constant $\frac{1}{2}$ and the field term $\frac{1}{4}\log|\Delta_L|$ do not depend on the base degree $n$. Although $\mathcal{O}_L$ need not be free over $\mathcal{O}_K$, it is a lattice of rank $2n$ in $L \otimes_{\mathbb{Q}} \mathbb{R}$, whose successive minima $\lambda_1 \le \dots \le \lambda_{2n}$ satisfy $\lambda_1 \cdots \lambda_{2n} \le |\Delta_L|^{1/2}$. We evaluate bivariate polynomials in $\mathcal{O}_L[z, z']$ along the Galois graph $\{(\alpha, \sigma(\alpha)) : \alpha \in \mathcal{O}_L\}$ at about $4X$ points $\alpha = \sum_k x_k \omega_k$, where the $\omega_k$ attain the successive minima and $0 \le x_k < N_k$ with $N_k$ roughly proportional to $1/\lambda_k$; all conjugates of these points are bounded by a quantity $B$ with $2n\log B = \log X + \frac{1}{2}\log|\Delta_L| + O(n\log(nC))$. We then restrict scalars all the way down to $\mathbb{Q}$: for a nonsingular $(RS) \times (RS)$ evaluation submatrix $M \in \mathrm{M}_{RS}(\mathcal{O}_L)$, the integer matrix $G := \operatorname{Res}_{L/\mathbb{Q}}(M) \in \mathrm{M}_{2nRS}(\mathbb{Z})$ satisfies $\det G = \mathrm{N}_{L/\mathbb{Q}}(\det M)$. In the archimedean estimate, the factor $2n$ from summing Hadamard's bound over all $2n$ embeddings of $L$ into $\mathbb{C}$ is exactly compensated by the bound for $\log B$, and the order of vanishing $J = \lfloor X/(nC) \rfloor$ is chosen so that the contribution of the derivatives, which is also multiplied by $2n$, is $O(\frac{1}{C})\log X$. On the non-archimedean side, every inert prime $\mathfrak{p}$ of $K$ induces the relative Frobenius coincidence $\alpha^{\mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p})} \equiv \sigma(\alpha) \pmod{\mathfrak{p}\mathcal{O}_L}$, and $\mathrm{N}_{L/\mathbb{Q}}(\mathfrak{p}\mathcal{O}_L) = \mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p})^2$ supplies the matching factor of $2$.
	
	Comparing Theorem~\ref{thm:main-LK} with the total prime-ideal sum in $K$ excludes Landau--Siegel zeros of $L(s, \chi_{L/K})$.
	
	\begin{theorem}[Exclusion of Landau--Siegel zeros for $L/K$]\label{thm:exclusion-LK}
		There exists an absolute integer constant $C_0 \ge 16$ with the following property. Let $L/K$ be a quadratic extension of number fields with $n = [K:\mathbb{Q}]$, and let $C \ge C_0$ be an integer such that
		\[
		C \log|\Delta_L| \ge C_0\, n \log(nC).
		\]
		Then $L(s, \chi_{L/K})$ has no real zero in the interval
		\[
		\left[1 - \frac{1}{10\, C \log|\Delta_L|},\, 1\right).
		\]
	\end{theorem}
	
	The two natural choices of $C$, namely $C = C_0 n$ and $C = C_0$, give the following.
	
	\begin{corollary}\label{cor:uniform}
		There exist absolute constants $c > 0$ and $A_0 \ge 1$ such that, for every quadratic extension $L/K$ of number fields with $n = [K:\mathbb{Q}]$, the following hold.
		\begin{enumerate}
			\item $L(s, \chi_{L/K})$ has no real zero in $\bigl[1 - \frac{c}{n \log|\Delta_L|},\, 1\bigr)$.
			\item If $\log|\Delta_L| \ge A_0\, n \log(2n)$, then $L(s, \chi_{L/K})$ has no real zero in $\bigl[1 - \frac{c}{\log|\Delta_L|},\, 1\bigr)$.
		\end{enumerate}
	\end{corollary}
	
	Theorem~\ref{thm:main-LK} is proved in \S\ref{sec:proof-main}, and Theorem~\ref{thm:exclusion-LK} and Corollary~\ref{cor:uniform} in \S\ref{sec:exclusion}.

	\begin{remark}[On the hypothesis of Corollary~\ref{cor:uniform}(2)]\label{rem:rootdisc}
		The hypothesis $\log|\Delta_L| \ge A_0 n \log(2n)$ is the lower bound $|\Delta_L|^{1/(2n)} \ge (2n)^{A_0/2}$ on the root discriminant of $L$. For each fixed $n$ it excludes only finitely many fields $L$, by the Hermite--Minkowski theorem, but it is a genuine restriction when $n$ varies: there are infinite families of number fields with bounded root discriminant, and for these only part~(1) is available. The restriction arises because the error term $O(n\log(nC))$ in Theorem~\ref{thm:main-LK} must be small compared to $\log X = C\log|\Delta_L|$. We do not know whether the factor $n$ in part~(1) can be removed in general.
	\end{remark}
	
	\begin{remark}[Relation to Stark's theorem]\label{rem:stark}
		Stark~\cite[Lemma~3]{stark1974} proved that for every number field $L \ne \mathbb{Q}$ the Dedekind zeta function $\zeta_L(s)$ has at most one zero in the interval $\bigl[1 - (4\log|\Delta_L|)^{-1},\, 1\bigr)$, necessarily simple; a weak form of this fact, Lemma~\ref{lem:one-zero} below, is what removes any hypothesis on $\zeta_K(s)$ from Theorem~\ref{thm:exclusion-LK}. Stark also proved~\cite[Lemma~10]{stark1974} that if $L$ is a number field of degree $n_L > 1$ and $\beta$ is a real zero of $\zeta_L(s)$ with
		\[
		1 - \frac{1}{c(L) \log|\Delta_L|} \le \beta < 1,
		\]
		then $\zeta_F(\beta) = 0$ for some quadratic subfield $F \subseteq L$; here $c(L) = 4$ if $L/\mathbb{Q}$ is normal, $c(L) = 16$ if there is a tower $\mathbb{Q} = k_0 \subset k_1 \subset \dots \subset k_m = L$ with each $k_{i}/k_{i-1}$ normal, and $c(L) = 4\, n_L!$ in general. Combined with the exclusion of Landau--Siegel zeros over $\mathbb{Q}$~\cite{openai2026siegel}, Stark's theorem already yields a zero-free interval $\bigl[1 - c'/\log|\Delta_L|,\, 1\bigr)$ for $\zeta_L(s)$ with an absolute constant $c' > 0$ whenever $L$ is the top of a tower of normal extensions (in particular for towers of quadratic extensions, cf.\ Corollary~\ref{cor:towers}), and a zero-free interval of length $\gg 1/(n_L!\, \log|\Delta_L|)$ for arbitrary $L$. The contribution of Corollary~\ref{cor:uniform} is therefore the dependence on the degree for fields without such a tower: the length of the zero-free interval for $L(s, \chi_{L/K})$ decays at most linearly in $n$ rather than factorially, and not at all when the root discriminant of $L$ is large in the sense of Remark~\ref{rem:rootdisc}.
	\end{remark}
	
	\begin{remark}[Comparison with the work of Banks]\label{rem:banks}
		Banks~\cite{banks2026basefield} treats the same relative situation by a different method. In our notation, for a quadratic extension $L/K$ he works in the auxiliary field $L(\xi)$, where $\xi$ is a primitive $\ell$-th root of unity for a suitable prime $\ell$, and adapts the argument of OpenAI in the form given by Kerr \cite{kerr2026siegel}, carried out in a Galois extension of the base field: simple vanishing at lattice points in several variables, a pigeonhole construction, and a zero estimate of Masser. We work in $L$ itself and use the determinant method of Green~\cite{green2026siegel}, with vanishing to high order in one variable. The results compare as follows.
		\begin{enumerate}
			\item \emph{Inert primes.} By~\cite[Theorem~1.1]{banks2026basefield}, for every $\varepsilon > 0$ the inert primes satisfy
			\[
			\sum_{\substack{\mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p}) \le X \\ \chi(\mathfrak{p}) = -1}} \frac{\log \mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p})}{\mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p})} \le \Big(\frac{1}{2} + \varepsilon\Big)\log X + O_{K,\varepsilon,C}(1)
			\]
			for $X = |\Delta_L|^C$ and every $C \ge C_0(\varepsilon)$, where $C_0(\varepsilon)$ does not depend on $K$, while the error term depends on $K$ in an unspecified way. Theorem~\ref{thm:main-LK} gives the same coefficient, also with a threshold for $C$ independent of $K$, as soon as $|\Delta_L|^C \ge (16nC)^{2n}$, and with the explicit error term $O(n\log(nC))$, which depends on $K$ only through $n$. Banks also notes, without details~\cite[Remark~7.1]{banks2026basefield}, that the determinant method over a base field should give the bound $\frac{1}{2}\bigl(\log X + \frac{1}{2}\log|\Delta_L|\bigr) + O(n + n\log\log X)$. This is what Theorem~\ref{thm:main-LK} gives on taking $C = \lfloor (\log X)/n \rfloor$, in the range $X \ge \max\bigl(|\Delta_L|^{1/2}, (16\log X)^{2n}\bigr)$, $\log X \ge 2n$.
			
			\item \emph{Exceptional zeros.} By~\cite[Corollary~1.2]{banks2026basefield}, every real zero $\beta \in (0,1)$ of $L(s, \chi_{L/K})$ satisfies $(1 - \beta)\log|\Delta_L| \ge c(K)$, for every quadratic extension $L/K$, with an effectively computable constant $c(K) > 0$. The dependence on $K$ comes from Mertens' theorem for $K$, which is governed by the real zeros of $\zeta_K(s)$ near $s = 1$, and is left open in~\cite[\S3.2]{banks2026basefield}. We observe that, in the present setting, such a zero cannot occur at the relevant scale: together with an exceptional zero of $L(s, \chi_{L/K})$ it would give $\zeta_L(s) = \zeta_K(s)L(s, \chi_{L/K})$ two real zeros close to $s = 1$, which is excluded by a classical argument of Stark~\cite{stark1974} (Lemma~\ref{lem:one-zero}). This allows us to replace Mertens' theorem by a smoothed explicit formula for $\zeta_K(s)$ in \S\ref{sec:exclusion}. As a result, Corollary~\ref{cor:uniform}(1) shows that one may take $c(K) = c/[K:\mathbb{Q}]$ with an absolute constant $c > 0$, and Corollary~\ref{cor:uniform}(2) that $c(K)$ may be replaced by an absolute constant when the root discriminant of $L$ is large.

			\item \emph{Scope.} Banks proves upper bounds for Chebotarev sums in arbitrary Galois extensions of number fields~\cite[Theorems~1.4 and~1.5]{banks2026basefield} and deduces an effective Brauer--Siegel theorem for the Galois extensions of a fixed base field~\cite[Theorem~1.3]{banks2026basefield}; we do not consider these questions here. We only note that using Corollary~\ref{cor:uniform}(1) in place of~\cite[Corollary~1.2]{banks2026basefield} in the proof of~\cite[Theorem~1.3]{banks2026basefield} makes the constant there depend on the base field only through its degree and through the real zeros of its Dedekind zeta function.
		\end{enumerate}
	\end{remark}

	\section{Auxiliary lemmas}\label{sec:aux}
	
	Throughout this section and the next, $L/K$ is a quadratic extension with $n = [K:\mathbb{Q}]$, and $C$ and $X$ are integers with $C\ge 2$ and $ X \ge \max\{|\Delta_L|^{1/2}, (16nC)^{2n}\}$, as in Theorem~\ref{thm:main-LK}. We fix the parameters
	\begin{equation}\label{eq:params-LK}
		R = X, \qquad S = J = \lfloor X/(nC) \rfloor, \qquad N_0 = 16nC.
	\end{equation}
	Since $X/(nC) \ge 1$ and $nC \ge 2$, we have
	\begin{equation}\label{eq:J-size}
		\frac{X}{2nC} \le J < X.
	\end{equation}
	For $\alpha \in L$ we write $\|\alpha\| := \max_{\tau} |\tau(\alpha)|$, the maximum being taken over the $2n$ embeddings $\tau : L \hookrightarrow \mathbb{C}$.
	
	\subsection{Successive minima}
	
	Although $\mathcal{O}_L$ need not be a free $\mathcal{O}_K$-module when the class number $h_K > 1$, its image in $L \otimes_{\mathbb{Q}} \mathbb{R}$ is always a lattice of rank $[L:\mathbb{Q}] = 2n$. For $1 \le k \le 2n$, let $\lambda_k$ be the $k$-th successive minimum of $\mathcal{O}_L$ with respect to $\|\cdot\|$, that is, the least real number $\lambda$ such that $\mathcal{O}_L$ contains $k$ elements, linearly independent over $\mathbb{Q}$, with $\|\cdot\| \le \lambda$. We recall the following result, a variant of  Minkowski's second theorem on successive minima, applied to the ring of integers $\mathcal{O}_L.$
	
	\begin{lemma}\label{lem:minima}
		There are elements $\omega_1, \dots, \omega_{2n} \in \mathcal{O}_L$, linearly independent over $\mathbb{Q}$, such that $\|\omega_k\| = \lambda_k$ for $1 \le k \le 2n$. Moreover,
		\[
		1 \le \lambda_1 \le \dots \le \lambda_{2n} \qquad\text{and}\qquad \lambda_1 \cdots \lambda_{2n} \le |\Delta_L|^{1/2}.
		\]
	\end{lemma}
	
	\begin{proof}
		Let $r_1$ and $r_2$ be the numbers of real and complex places of $L$, so that $r_1 + 2r_2 = 2n$, and embed $\mathcal{O}_L$ as a lattice in $L \otimes_{\mathbb{Q}} \mathbb{R} \cong \mathbb{R}^{r_1} \times \mathbb{C}^{r_2}$, equipped with Lebesgue measure; its covolume is $2^{-r_2} |\Delta_L|^{1/2}$. On this space $\|\cdot\|$ is the maximum norm, whose unit ball $\{x : |x_v| \le 1 \text{ for all places } v \mid \infty\}$ is convex, symmetric about the origin, and of volume $2^{r_1} \pi^{r_2}$. Since the lattice is discrete, the successive minima are attained by linearly independent lattice vectors $\omega_1, \dots, \omega_{2n}$; see~\cite[Ch.~VIII]{cassels1959}. By Minkowski's second theorem~\cite[Ch.~VIII, Theorem~V]{cassels1959},
		\[
		\lambda_1 \cdots \lambda_{2n} \le \frac{2^{2n} \cdot 2^{-r_2} |\Delta_L|^{1/2}}{2^{r_1} \pi^{r_2}} = \left(\frac{2}{\pi}\right)^{r_2} |\Delta_L|^{1/2} \le |\Delta_L|^{1/2}.
		\]
		Finally, every nonzero $\alpha \in \mathcal{O}_L$ satisfies $\prod_{\tau} |\tau(\alpha)| = |\mathrm{N}_{L/\mathbb{Q}}(\alpha)| \ge 1$, hence $\|\alpha\| \ge 1$; thus $\lambda_1 \ge 1$.
	\end{proof}
	
	We fix once and for all elements $\omega_1, \dots, \omega_{2n}$ as in Lemma~\ref{lem:minima}. They need not form a $\mathbb{Z}$-basis of $\mathcal{O}_L$.
	
	\subsection{The box}
	
	A box with equal sides in the coordinates $\omega_1, \dots, \omega_{2n}$ would produce points whose size is governed by $\lambda_{2n}$, which may be as large as $|\Delta_L|^{1/2}$. We use instead a box whose $k$-th side is roughly proportional to $1/\lambda_k$, and discard the coordinates in which this side would be too short for the zero estimate. Put
	\begin{equation}\label{eq:T}
		T := 2N_0 \bigl(4X \lambda_1 \cdots \lambda_{2n}\bigr)^{1/(2n)}.
	\end{equation}
	
	\begin{lemma}\label{lem:box}
		There exist an integer $\kappa$ with $n + 1 \le \kappa \le 2n$ and integers $N_1, \dots, N_\kappa$ such that
		\begin{enumerate}
			\item $N_0 \le N_k \le T/\lambda_k$ for $1 \le k \le \kappa$, and
			\item $4X \le N_1 \cdots N_\kappa < 8X$.
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		Since, by Lemma~\ref{lem:minima}, the $\lambda_k$ are nondecreasing, the set of indices $k$ with $T/\lambda_k \ge N_0$ is of the form $\{1, \dots, \kappa\}$; this defines $\kappa$. Put $m_k := \lfloor T/\lambda_k \rfloor$ for $1 \le k \le \kappa$, so that $N_0 \le m_k \le T/\lambda_k$.
		
		\emph{We have $\kappa \ge n + 1$.} By Lemma~\ref{lem:minima}, $\lambda_k \ge 1$ for all $k$ and $\lambda_k \ge \lambda_{n+1}$ for $k > n$, hence $\lambda_{n+1}^n \le \lambda_1 \cdots \lambda_{2n} \le |\Delta_L|^{1/2} \le X$. Therefore
		\[
		\Big(\frac{T}{N_0}\Big)^{2n} = 4^{n+1} X \lambda_1 \cdots \lambda_{2n} \ge 4^{n+1} \lambda_{n+1}^{2n} > \lambda_{n+1}^{2n},
		\]
		that is, $T/\lambda_{n+1} > N_0$.
		
		\emph{We have $m_1 \cdots m_\kappa \ge 4X$.} For $k \le \kappa$ we have $m_k \ge T/(2\lambda_k) \ge T/(2N_0\lambda_k)$, because $\lfloor x \rfloor \ge x/2$ for $x \ge 1$; for $k > \kappa$ we have $T/(2N_0\lambda_k) < 1$. Hence
		\[
		m_1 \cdots m_\kappa \ge \prod_{k=1}^{2n} \frac{T}{2N_0\lambda_k} = \frac{T^{2n}}{(2N_0)^{2n} \lambda_1 \cdots \lambda_{2n}} = 4X.
		\]
		
		\emph{Choice of the $N_k$.} Start from the $\kappa$-tuple $(N_0, \dots, N_0)$, whose product is $N_0^\kappa \le N_0^{2n} = (16nC)^{2n} \le X < 4X$, and increase the coordinates one unit at a time, the $k$-th coordinate never exceeding $m_k$, until the tuple $(m_1, \dots, m_\kappa)$ is reached, whose product is at least $4X$. At each step the product is multiplied by a factor of at most $1 + 1/N_0 < 2$. Hence the first tuple $(N_1, \dots, N_\kappa)$ in this process whose product is at least $4X$ has product less than $8X$, and it satisfies $N_0 \le N_k \le m_k \le T/\lambda_k$.
	\end{proof}
	
	We fix $\kappa$ and $N_1, \dots, N_\kappa$ as in Lemma~\ref{lem:box}, and put
	\[
	\mathcal{N} := \prod_{k=1}^{\kappa} \{0, 1, \dots, N_k - 1\} \subset \mathbb{Z}^\kappa, \qquad P := |\mathcal{N}| = N_1 \cdots N_\kappa, \qquad 4X \le P < 8X.
	\]
	Consider the $P$ integral elements
	\[
	\alpha_{{x}} := \sum_{k=1}^{\kappa} x_k\, \omega_k \in \mathcal{O}_L \qquad ({x}=(x_1,...,x_{\kappa}) \in \mathcal{N}),
	\]
	which are pairwise distinct because the $\omega_k$ are linearly independent over $\mathbb{Q}$, and list them in some fixed order as $\alpha_1, \dots, \alpha_P$. By Lemma~\ref{lem:box}(1), every one of them satisfies
	\begin{equation}\label{eq:B}
		\|\alpha_i\| \le \sum_{k=1}^{\kappa} (N_k - 1)\lambda_k \le \kappa T \le B := 2nT.
	\end{equation}
	Set $P_i := (\alpha_i, \sigma(\alpha_i)) \in \mathcal{O}_L \times \mathcal{O}_L$. Define the free $\mathcal{O}_L$-module of rank $RS$
	\[
	\mathcal{P}_{R,S} := \operatorname{Span}_{\mathcal{O}_L}\big\{ z^r (z')^s : 0 \le r < R,\; 0 \le s < S \big\} \subset \mathcal{O}_L[z, z'],
	\]
	and the $\mathcal{O}_L$-linear $J$-jet evaluation map
	\[
	\operatorname{Ev} : \mathcal{P}_{R,S} \longrightarrow  \mathcal{O}_L^{P J}, \qquad F(z, z') \longmapsto \Big(\partial_z^j F(\alpha_i, \sigma(\alpha_i))\Big)_{1 \le i \le P,\; 0 \le j < J}.
	\]
	
	\subsection{Injectivity of the evaluation map}
	
	Since the sides of our box are unequal, we need the Schwarz--Zippel lemma in the following form.
	
	\begin{lemma}\label{lem:grid}
		Let $\kappa \ge 1$, let $S_1, \dots, S_\kappa \subset \mathbb{C}$ be finite nonempty sets, and let $G \in \mathbb{C}[x_1, \dots, x_\kappa]$ be a nonzero polynomial of total degree $D$. Then
		\[
		\#\{x \in S_1 \times \dots \times S_\kappa : G(x) = 0\} \le D \cdot \frac{|S_1| \cdots |S_\kappa|}{\min_{k} |S_k|}.
		\]
	\end{lemma}
	
	\begin{proof}
		We argue by induction on $\kappa$, the case $\kappa = 1$ being clear. Let $\kappa \ge 2$, and write $G = \sum_{j=0}^{e} G_j(x_1, \dots, x_{\kappa-1})\, x_\kappa^j$ with $G_e \ne 0$, so that $G_e$ has total degree at most $D - e$. Put $\Pi' := |S_1| \cdots |S_{\kappa-1}|$ and $\mu' := \min_{k < \kappa} |S_k|$. By the induction hypothesis, there are at most $(D - e)\Pi'/\mu'$ points $x' \in S_1 \times \dots \times S_{\kappa-1}$ with $G_e(x') = 0$, and above each of them there are at most $|S_\kappa|$ zeros of $G$. Above each of the remaining points $x'$, of which there are at most $\Pi'$, the polynomial $G(x', x_\kappa)$ in $x_\kappa$ is nonzero of degree $e$ and so has at most $e$ zeros. Altogether the number of zeros of $G$ is at most
		\[
		(D - e)\frac{\Pi' |S_\kappa|}{\mu'} + e\, \Pi' = \Pi' |S_\kappa| \Big(\frac{D - e}{\mu'} + \frac{e}{|S_\kappa|}\Big) \le D \cdot \frac{\Pi' |S_\kappa|}{\min(\mu', |S_\kappa|)}. \qedhere
		\]
	\end{proof}
	
	\begin{lemma}\label{lem:inj-LK}
		The evaluation map $\operatorname{Ev}$ is injective.
	\end{lemma}
	
	\begin{proof}
		We verify the hypotheses of Lemma~2.2 in \cite{mawia2026siegel} (which is Lemma~3.1 in \cite{green2026siegel}) with the $P$ points $P_i = (\alpha_i, \sigma(\alpha_i))$, embedded in $\mathbb{C}^2$ via any fixed embedding $L \hookrightarrow \mathbb{C}$.
		\begin{enumerate}
			\item Since the $\alpha_i$ are pairwise distinct and $\sigma$ is an automorphism of $L$, the elements $\sigma(\alpha_i)$ are pairwise distinct.
			\item Consider the $\mathbb{C}$-linear map $\Phi : \mathbb{C}^{\kappa} \to \mathbb{C}^2$ given by
			\[
			\Phi(x_1, \dots, x_{\kappa}) = \Big(\sum_{k \le \kappa} x_k \omega_k,\; \sum_{k \le \kappa} x_k \sigma(\omega_k)\Big),
			\]
			so that $P_i = \Phi(x)$ when $\alpha_i = \alpha_x$. We claim that $\Phi$ is surjective. The $\kappa \ge n + 1$ elements $\omega_1, \dots, \omega_\kappa$ are linearly independent over $\mathbb{Q}$, so they cannot all lie in $\omega_1 K$, a $\mathbb{Q}$-vector space of dimension $n$. Hence there is $k \le \kappa$ with $\omega_k/\omega_1 \notin K$, that is, $\sigma(\omega_k/\omega_1) \ne \omega_k/\omega_1$, and then $\omega_1 \sigma(\omega_k) - \omega_k \sigma(\omega_1) \ne 0$; the vectors $(\omega_1, \sigma(\omega_1))$ and $(\omega_k, \sigma(\omega_k))$ in the image of $\Phi$ are therefore linearly independent over $\mathbb{C}$. Consequently, for any nonzero polynomial $F \in \mathbb{C}[z, z']$, the pullback $F \circ \Phi \in \mathbb{C}[x_1, \dots, x_{\kappa}]$ is a nonzero polynomial of total degree at most $\deg F$. By Lemma~\ref{lem:grid} applied to $F \circ \Phi$ on $\mathcal{N}$, together with $N_k \ge N_0 = 16nC$, $P < 8X$ and~\eqref{eq:J-size},
			\[
			\#\{i : F(P_i) = 0\} \le \frac{P}{\min_k N_k}\, \deg F \le \frac{8X}{16nC}\, \deg F = \frac{X}{2nC}\, \deg F \le J \deg F.
			\]
			Hence hypothesis~(2) of \cite[Lemma~2.2]{mawia2026siegel} holds.
		\end{enumerate}
		Finally, $P J \ge 4XJ > 3XJ + J^2 = 2RS + J(R + S)$ by~\eqref{eq:params-LK}, since $J < X$. This implies that $\operatorname{Ev}$ is injective.
	\end{proof}
	
	\subsection{The Frobenius congruence}
	
	Next, we need, as in \cite{mawia2026siegel}, the following Galois--Frobenius coincidence lemma.
	
	\begin{lemma}\label{lem:frob-LK}
		Let $\mathfrak{p}$ be a prime ideal of $\mathcal{O}_K$ that is inert in $L/K$, and set $q_{\mathfrak{p}} := \mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p})$. Define $\psi_{\mathfrak{p}}(z, z') := z^{q_{\mathfrak{p}}} - z' \in \mathbb{Z}[z, z']$. Then for all integers $h, j \ge 0$, every polynomial $Q \in \mathcal{O}_L[z, z']$, and every $\alpha \in \mathcal{O}_L$,
		\[
		\partial_z^j \big(\psi_{\mathfrak{p}}(z, z')^h Q(z, z')\big)\Big|_{(z,z') = (\alpha, \sigma(\alpha))} \in (\mathfrak{p}\mathcal{O}_L)^h.
		\]
	\end{lemma}
	
	\begin{proof}
		Since $\mathfrak{p}$ is inert in $L/K$, the ideal $\mathfrak{p}\mathcal{O}_L$ is prime in $\mathcal{O}_L$ with residue field $\mathcal{O}_L / \mathfrak{p}\mathcal{O}_L \cong \mathbb{F}_{q_{\mathfrak{p}}^2}$, a quadratic extension of $\mathcal{O}_K/\mathfrak{p} \cong \mathbb{F}_{q_{\mathfrak{p}}}$. The decomposition group of $\mathfrak{p}\mathcal{O}_L$ is all of $\operatorname{Gal}(L/K)$, and it maps onto the Galois group of the residue field extension, which has order $2$ and is generated by the Frobenius map $u \mapsto u^{q_{\mathfrak{p}}}$. Hence $\sigma$ induces the map $u \mapsto u^{q_{\mathfrak{p}}}$ on $\mathcal{O}_L / \mathfrak{p}\mathcal{O}_L$. Thus $\alpha^{q_{\mathfrak{p}}} \equiv \sigma(\alpha) \pmod{\mathfrak{p}\mathcal{O}_L}$, i.e., $\psi_{\mathfrak{p}}(\alpha, \sigma(\alpha)) \in \mathfrak{p}\mathcal{O}_L$ for every $\alpha \in \mathcal{O}_L$.
		
		For $j \ge 1$, the derivative $\partial_z^j \psi_{\mathfrak{p}}(z, z')$ equals $q_{\mathfrak{p}}(q_{\mathfrak{p}} - 1)\cdots(q_{\mathfrak{p}} - j + 1) z^{q_{\mathfrak{p}} - j}$ (for $j \le q_{\mathfrak{p}}$) or $0$ (for $j > q_{\mathfrak{p}}$). Since $q_{\mathfrak{p}} = \mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p}) \in \mathfrak{p} \cap \mathbb{Z}$, every $z$-derivative of $\psi_{\mathfrak{p}}$ of order $j \ge 1$ takes values in $\mathfrak{p}\mathcal{O}_L$ on $\mathcal{O}_L \times \mathcal{O}_L$. By the Leibniz product rule, $\partial_z^j(\psi_{\mathfrak{p}}^h Q)$ is a $\mathbb{Z}$-linear combination of products of $h$ factors of the form $\partial_z^{j_m}\psi_{\mathfrak{p}}$ with one factor $\partial_z^{j_0} Q$; evaluated at $(\alpha, \sigma(\alpha))$, each such product lies in $(\mathfrak{p}\mathcal{O}_L)^h$.
	\end{proof}
	
	\subsection{Sums over prime ideals}
	
	Above each rational prime $p$ there are at most $n$ prime ideals $\mathfrak{p}$ of $K$; more precisely, the fundamental identity $\sum_{\mathfrak{p} \mid p} e_{\mathfrak{p}}f_{\mathfrak{p}} = n$ implies that their residue degrees $f_{\mathfrak{p}}$ satisfy $\sum_{\mathfrak{p} \mid p} f_{\mathfrak{p}} \le n$, and $\mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p}) = p^{f_{\mathfrak{p}}}$. Writing $q_{\mathfrak{p}} = \mathrm{N}_{K/\mathbb{Q}}(\mathfrak{p})$, we deduce from Chebyshev's and Mertens' estimates over $\mathbb{Q}$ that, for all real $x \ge 1$ and $y \ge 2$,
	\begin{equation}\label{eq:prime-sums}
		\sum_{q_{\mathfrak{p}} \le x} \log q_{\mathfrak{p}} \le 2nx, \qquad
		\sum_{q_{\mathfrak{p}} \le x} \frac{\log q_{\mathfrak{p}}}{q_{\mathfrak{p}}} \le n\bigl(\log x + O(1)\bigr), \qquad
		\sum_{q_{\mathfrak{p}} \ge y} \frac{\log q_{\mathfrak{p}}}{q_{\mathfrak{p}}^2} \le \frac{2n(1 + \log y)}{y}.
	\end{equation}
	Indeed, the primes $\mathfrak{p} \mid p$ contribute at most $n\log p$ to the first sum and at most $n(\log p)/p$ to the second, and only the primes $p \le x$ contribute. For the third, at most $n$ prime ideals have a given norm $\nu$, and $\sum_{\nu \ge y} (\log\nu)/\nu^2 \le (\log y)/y^2 + \int_y^\infty (\log t)/t^2\, dt \le 2(1 + \log y)/y$.
	
	\section{Proof of Theorem~\ref{thm:main-LK}}\label{sec:proof-main}
	
	By Lemma~\ref{lem:inj-LK}, the $(RS) \times (P J)$ matrix $V$ of $\operatorname{Ev}$ has full row rank $RS$ over $L$. Select a nonsingular $(RS) \times (RS)$ submatrix $M \in \mathrm{M}_{RS}(\mathcal{O}_L)$ with rows $w_{r,s} \in \mathcal{O}_L^{RS}$, and set $\Delta := \det M \in \mathcal{O}_L \setminus \{0\}$. Viewing $\mathcal{O}_L^{RS} \cong \mathbb{Z}^{2nRS}$ via a $\mathbb{Z}$-basis of $\mathcal{O}_L$, the Weil restriction of scalars
	\[
	G := \operatorname{Res}_{L/\mathbb{Q}}(M) \in \mathrm{M}_{2nRS}(\mathbb{Z})
	\]
	satisfies
	\[
	\det G = \mathrm{N}_{L/\mathbb{Q}}(\Delta) = \prod_{\tau : L \hookrightarrow \mathbb{C}} \det(\tau(M)) \in \mathbb{Z} \setminus \{0\}.
	\]
	
	\begin{remark} 
		As in \cite[\S4]{mawia2026siegel}, one may avoid choosing a submatrix $M$ by working with the finite index $I = [\Lambda_{\mathrm{sat}} : \Lambda]$ of the $\mathcal{O}_L$-lattice $\Lambda = \operatorname{Ev}(\mathcal{P}_{R,S})$ inside its saturation $\Lambda_{\mathrm{sat}} = (\Lambda \otimes_{\mathbb{Z}} \mathbb{Q}) \cap \mathcal{O}_L^{P J}$. Two small adaptations are needed. Since an inert prime $\mathfrak{p}$ need not be principal, in the non-archimedean bound below one replaces the vectors $p^{-h} \tilde{v}_{r,s}$ of \cite[Lemma~4.1]{mawia2026siegel} by the $\mathcal{O}_L$-lattice $\Lambda_{\mathfrak{p}} := \bigoplus_{r,s} (\mathfrak{p}\mathcal{O}_L)^{-h_{r,s}(\mathfrak{p})}\, \tilde{v}_{r,s} \subseteq \Lambda_{\mathrm{sat}}$, where $\tilde{v}_{r,s} := \operatorname{Ev}\bigl(\tilde{F}_{r,s}^{(\mathfrak{p})}\bigr)$ with $h_{r,s}(\mathfrak{p})$ and $\tilde{F}_{r,s}^{(\mathfrak{p})}$ as defined below, for which $[\Lambda_{\mathfrak{p}} : \Lambda] = q_{\mathfrak{p}}^{2\sum_{r,s} h_{r,s}(\mathfrak{p})}$; as the quotients $\Lambda_{\mathfrak{p}}/\Lambda$ are supported at distinct primes of $\mathcal{O}_L$, the product of these indices over all inert $\mathfrak{p}$ divides $I$. On the archimedean side, the argument of \cite[Remark~4.3]{mawia2026siegel} shows that $I$ divides $|\det G|$ for every choice of $M$, so that the upper bound~\eqref{eq:arch-LK-final} for $\log|\det G|$ also bounds $\log I$.
	\end{remark}
	
	\subsection*{Non-archimedean lower bound}
	Fix an inert prime $\mathfrak{p}$ of $\mathcal{O}_K$ with $q_{\mathfrak{p}} \le X$, and set $h_{r,s}(\mathfrak{p}) := \min(\lfloor r / q_{\mathfrak{p}} \rfloor, S - 1 - s)$. Ordering the rows of $M$ by increasing $r$ and applying the $\mathbb{Z}$-unitriangular row operations corresponding to
	\[
	\tilde{F}_{r,s}^{(\mathfrak{p})}(z, z') := z^{r - q_{\mathfrak{p}} h_{r,s}(\mathfrak{p})} \psi_{\mathfrak{p}}(z, z')^{h_{r,s}(\mathfrak{p})} (z')^s
	\]
	produces a matrix $\tilde{M}^{(\mathfrak{p})} \in \mathrm{M}_{RS}(\mathcal{O}_L)$ with $\det \tilde{M}^{(\mathfrak{p})} = \Delta$, all of whose entries in the $(r,s)$-row lie in $(\mathfrak{p}\mathcal{O}_L)^{h_{r,s}(\mathfrak{p})}$ by Lemma~\ref{lem:frob-LK}. Consequently, $\Delta \in (\mathfrak{p}\mathcal{O}_L)^{\sum_{r,s} h_{r,s}(\mathfrak{p})}$. Because distinct inert primes $\mathfrak{p}$ of $\mathcal{O}_K$ generate distinct prime ideals $\mathfrak{p}\mathcal{O}_L$ in the Dedekind domain $\mathcal{O}_L$, we obtain, for the set of inert primes with $nC \le q_{\mathfrak{p}} \le X$, the ideal divisibility
	\[
	\prod_{\substack{nC \le q_{\mathfrak{p}} \le X \\ \chi(\mathfrak{p}) = -1}} (\mathfrak{p}\mathcal{O}_L)^{\sum_{r,s} h_{r,s}(\mathfrak{p})} \;\Big|\; \Delta\mathcal{O}_L.
	\]
	The inert primes with $q_{\mathfrak{p}} < nC$ are discarded here because their contribution to the error term below would be too large; they are accounted for at the end of the proof. Taking the absolute norm $\mathrm{N}_{L/\mathbb{Q}}$ and using $\mathrm{N}_{L/\mathbb{Q}}(\mathfrak{p}\mathcal{O}_L) = q_{\mathfrak{p}}^2$ yields
	\begin{equation}\label{eq:padic-LK}
		\log |\det G| = \log |\mathrm{N}_{L/\mathbb{Q}}(\Delta)| \ge 2 \sum_{\substack{nC \le q_{\mathfrak{p}} \le X \\ \chi(\mathfrak{p}) = -1}} \log q_{\mathfrak{p}} \sum_{\substack{0 \le r < R \\ 0 \le s < S}} \min\!\left(\left\lfloor \frac{r}{q_{\mathfrak{p}}} \right\rfloor,\, S - 1 - s\right).
	\end{equation}
	For any integer $k \ge 0$ we have $\sum_{0 \le s < S} \min(k, S - 1 - s) \ge Sk - k^2$. Applying this with $k = \lfloor r/q \rfloor$, where $r/q - 1 < k \le r/q$, and summing over $r$, we get for every integer $q \ge 1$
	\[
	\sum_{\substack{0 \le r < R \\ 0 \le s < S}} \min\!\left(\left\lfloor \frac{r}{q} \right\rfloor,\, S - 1 - s\right)
	\ge \sum_{0 \le r < R} \Big(\frac{Sr}{q} - S - \frac{r^2}{q^2}\Big)
	\ge \frac{R^2 S}{2q} - \frac{RS}{2q} - RS - \frac{R^3}{3q^2}.
	\]
	Hence the right-hand side of~\eqref{eq:padic-LK} is at least
	\[
	R^2 S \sum_{\substack{nC \le q_{\mathfrak{p}} \le X \\ \chi(\mathfrak{p}) = -1}} \frac{\log q_{\mathfrak{p}}}{q_{\mathfrak{p}}}
	- RS \sum_{q_{\mathfrak{p}} \le X} \frac{\log q_{\mathfrak{p}}}{q_{\mathfrak{p}}}
	- 2RS \sum_{q_{\mathfrak{p}} \le X} \log q_{\mathfrak{p}}
	- \frac{2R^3}{3} \sum_{q_{\mathfrak{p}} \ge nC} \frac{\log q_{\mathfrak{p}}}{q_{\mathfrak{p}}^2}.
	\]
	We bound the three error terms by~\eqref{eq:prime-sums}, recalling that $R = X$ and that $R/S \le 2nC$ by~\eqref{eq:J-size}. The first is at most $n(\log X + O(1))RS = O(R^2 S)$, since $n\log X \le X$. The second is at most $4nX \cdot RS = 4n R^2 S$. The third is at most
	\[
	\frac{4nR^3(1 + \log(nC))}{3nC} \le \frac{8n}{3}\bigl(1 + \log(nC)\bigr) R^2 S.
	\]
	Since $nC \ge 2$, all three are $O(n\log(nC)) R^2 S$, and therefore
	\begin{equation}\label{eq:padic-LK-final}
		\log|\det G| \ge R^2 S \Bigg( \sum_{\substack{nC \le q_{\mathfrak{p}} \le X \\ \chi(\mathfrak{p}) = -1}} \frac{\log q_{\mathfrak{p}}}{q_{\mathfrak{p}}} - O\bigl(n\log(nC)\bigr) \Bigg).
	\end{equation}
	
	\subsection*{Archimedean upper bound}
	Let $\tau : L \hookrightarrow \mathbb{C}$ be an embedding; note that $\tau \circ \sigma$ is also an embedding of $L$, where $\sigma$ is, as fixed at the beginning of \S\ref{sec:Prel}, the nontrivial element of $\operatorname{Gal}(L/K)$. By~\eqref{eq:B},
	\[
	|\tau(\alpha_i)|,\; |\tau(\sigma(\alpha_i))| \le B = 2nT
	\]
	for every $i$, and we clearly have $B \ge 1$. Hence every entry of the $(r,s)$-row $\tau(w_{r,s})$ of $\tau(M)$ has modulus at most $R^J B^{r+s}$, so $\|\tau(w_{r,s})\|_2 \le (RS)^{1/2} R^J B^{r+s}$. Applying Hadamard's inequality to each of the $2n$ matrices $\tau(M)$ yields
	\begin{align*}
		\log |\det G| &= \sum_{\tau : L \hookrightarrow \mathbb{C}} \log |\det(\tau(M))| \\
		& \le  n RS(R + S)\log B + 2nJRS\log R + n RS\log(RS).
	\end{align*}
	To bound the term $nRS(R+S)\log B$, we first use  \eqref{eq:params-LK}, \eqref{eq:T} and Lemma~\ref{lem:minima} to get
	\begin{align*}
		\log B &= \log(4nN_0) + \frac{1}{2n}\log\bigl(4X\lambda_1 \cdots \lambda_{2n}\bigr) \\
		&\le \frac{1}{2n}\Big(\log X + \frac{1}{2}\log|\Delta_L|\Big) + \log(64n^2 C) + \frac{\log 2}{n},
	\end{align*}
	which gives
	\[
	n \log B \le \frac{1}{2}\log X + \frac{1}{4}\log|\Delta_L| + O\bigl(n\log(nC)\bigr).
	\]
	Since $S/R \le 1/(nC)$ and $\log|\Delta_L| \le 2\log X$, it follows that
	\begin{align*}
		nRS(R+S)\log B &\le R^2 S \Big(1 + \frac{1}{nC}\Big)\, n\log B \\
		&\le R^2 S \left( \Big(\frac{1}{2} + \frac{1}{C}\Big)\log X + \frac{1}{4}\log|\Delta_L| + O\bigl(n\log(nC)\bigr) \right).
	\end{align*}
	Again by \eqref{eq:params-LK}, the two remaining terms are easily seen to satisfy $2nJRS\log R \le \frac{2}{C} R^2 S \log X$ and $nRS\log(RS) \le 2nRS\log X \le \frac{1}{C} R^2 S\log X$, respectively. Altogether,
	\begin{equation}\label{eq:arch-LK-final}
		\log |\det G| \le R^2 S \left( \Big(\frac{1}{2} + O\!\Big(\frac{1}{C}\Big)\Big)\log X + \frac{1}{4}\log|\Delta_L| + O\bigl(n\log(nC)\bigr) \right),
	\end{equation}
	with absolute implied constants.
	
	\subsection*{Conclusion}
	Comparing~\eqref{eq:padic-LK-final} with~\eqref{eq:arch-LK-final} and dividing by $R^2 S$ gives the bound of Theorem~\ref{thm:main-LK} for the sum over the inert primes with $nC \le q_{\mathfrak{p}} \le X$. By~\eqref{eq:prime-sums}, the primes with $q_{\mathfrak{p}} < nC$ contribute at most $n(\log(nC) + O(1)) = O(n\log(nC))$ to the sum over all inert primes with $q_{\mathfrak{p}} \le X$. This proves the first assertion of Theorem~\ref{thm:main-LK}. The second follows from it, since for $X = |\Delta_L|^C$ we have $X \ge |\Delta_L|^{1/2}$ and $\frac{1}{4}\log|\Delta_L| = \frac{1}{4C}\log X$.
	
	\section{Exclusion of Landau--Siegel zeros}\label{sec:exclusion}
	
	Throughout this section, $\mathrm{N}(\cdot) = \mathrm{N}_{K/\mathbb{Q}}(\cdot)$. We recall the partial-fraction expansion of $-\zeta_F'/\zeta_F$ for a number field $F$ of degree $n_F$, which follows from Hadamard's factorisation and the functional equation of the completed zeta function; see, e.g., Stark~\cite[Lemma~1]{stark1974} or Lagarias--Odlyzko~\cite[Lemma~5.1]{lagarias1977}. For all real $s \in (1, 2]$,
	\begin{equation}\label{eq:hadamard-dedekind}
		-\frac{\zeta_F'}{\zeta_F}(s)
		= \frac{1}{s - 1}
		- \sum_{\rho_F} \operatorname{Re}\!\left(\frac{1}{s - \rho_F}\right)
		+ \frac{1}{2}\log|\Delta_F| + O(n_F),
	\end{equation}
	where the sum runs over the nontrivial zeros $\rho_F$ of $\zeta_F(s)$ (with multiplicity), every term $\operatorname{Re}\bigl((s - \rho_F)^{-1}\bigr)$ is strictly positive, and the implied constant is absolute. We fix an absolute constant $c_3 \ge 1$ such that the term $O(n_F)$ in~\eqref{eq:hadamard-dedekind} is at most $c_3 n_F$ in absolute value. Note also that the left-hand side of~\eqref{eq:hadamard-dedekind} is positive.
	
	The following weak form of~\cite[Lemma~3]{stark1974} is all we need about competing zeros.
	
	\begin{lemma}\label{lem:one-zero}
		For every number field $F$ of degree $n_F$, the Dedekind zeta function $\zeta_F(s)$ has at most one real zero, counted with multiplicity, in the interval
		\[
		\left(1 - \frac{1}{3\log|\Delta_F| + 6 c_3 n_F},\, 1\right).
		\]
	\end{lemma}
	
	\begin{proof}
		Suppose that $\zeta_F(s)$ has two real zeros $\beta_1, \beta_2$ (possibly equal, if the zero is multiple) in $[1 - \delta, 1)$ for some $0 < \delta < (3\log|\Delta_F| + 6c_3 n_F)^{-1}$; note that $\delta < \frac{1}{6}$. Apply~\eqref{eq:hadamard-dedekind} at $s = 1 + 2\delta$, discarding all zeros except $\beta_1$ and $\beta_2$. Since $s - \beta_i \le 3\delta$, we obtain
		\[
		0 < -\frac{\zeta_F'}{\zeta_F}(1 + 2\delta) \le \frac{1}{2\delta} - \frac{2}{3\delta} + \frac{1}{2}\log|\Delta_F| + c_3 n_F = -\frac{1}{6\delta} + \frac{1}{2}\log|\Delta_F| + c_3 n_F,
		\]
		that is, $\delta > (3\log|\Delta_F| + 6c_3 n_F)^{-1}$, a contradiction.
	\end{proof}
	
	We shall also use Minkowski's lower bound for the discriminant (see, e.g.,~\cite[Ch.~III, \S2]{neukirch1999}): for every number field $F$ of degree $n_F$,
	\[
	|\Delta_F|^{1/2} \ge \frac{n_F^{n_F}}{n_F!}\Big(\frac{\pi}{4}\Big)^{n_F/2}.
	\]
	Since $(1 + 1/m)^m \ge 2$ for every integer $m \ge 1$, induction gives $m^{m}/m! \ge 2^{m - 1}$ for every integer $m\ge 1$, and hence $\log|\Delta_F| \ge n_F\bigl(2\log 2 + \log({\pi}/{4})\bigr) - 2\log 2 \ge n_F - 2\log 2$. For $n_F \ge 3$ the right-hand side is at least $n_F/3$, and for $n_F = 2$ we have $\log|\Delta_F| \ge \log 3 > {2}/{3}$. Therefore
	\begin{equation}\label{eq:minkowski-disc}
		[F:\mathbb{Q}] \le c_4 \log|\Delta_F| \qquad \text{for every number field } F \ne \mathbb{Q},
	\end{equation}
	with $c_4 := 3$.

	\begin{proof}[Proof of Theorem~\ref{thm:exclusion-LK}]
		The hypothesis $C\log|\Delta_L| \ge C_0\, n\log(nC)$ says precisely that, for $X = |\Delta_L|^C$, the main term $\log X$ in Theorem~\ref{thm:main-LK} dominates the error term $O(n\log(nC))$, which is the field-independent cost of a box with at least $16nC$ points in each direction; this is what allows the comparison of the inert-prime bound with the total prime-ideal sum in Step~4 below.
		
		Let $C_0 \ge \max\bigl(16,\, 50(3 + 12 c_3 c_4) + 1\bigr)$ be an integer, to be chosen sufficiently large in the course of the proof, and let $L/K$, $n$ and $C$ be as in the theorem, with $\chi = \chi_{L/K}$. Put
		\[
		X := |\Delta_L|^C, \qquad c_0 := 50, \qquad c_1 := \frac{1}{10}.
		\]
		Then $X \ge |\Delta_L|^{1/2}$, and by the hypothesis of the theorem
		\begin{equation}\label{eq:logX-large}
			\log X = C\log|\Delta_L| \ge C_0\, n\log(nC).
		\end{equation}
		Since $nC \ge C \ge C_0 \ge 16$, we have $\log(16nC) \le 2\log(nC)$, and therefore~\eqref{eq:logX-large} gives $\log X \ge 2n\log(16nC)$, that is, $X \ge (16nC)^{2n}$. Hence Theorem~\ref{thm:main-LK} applies.
		Moreover, $n \le c_4\log|\Delta_L|$ by~\eqref{eq:minkowski-disc}, and ${1}/\big({10\,C\log|\Delta_L|}\big) = {c_1}/{\log X}$. Suppose for contradiction that $L(\beta, \chi) = 0$ for some real $\beta = 1 - \eta$ with $0 < \eta \le {c_1}/{\log X}$.
		
		\medskip
		\noindent\textbf{Step 1: No competing zero of $\zeta_K(s)$.}
		We claim that $\zeta_K(s)$ has no real zero in $\bigl[1 - \frac{c_0}{\log X},\, 1\bigr)$. Indeed, since $L(s, \chi)$ is entire and $c_1 \le c_0$, such a zero would give $\zeta_L(s) = \zeta_K(s) L(s, \chi)$ at least two real zeros, counted with multiplicity, in this interval. But, using $n \le c_4\log|\Delta_L|$ and $C \ge C_0 > 50(3 + 12c_3c_4)$,
		\[
		\frac{c_0}{\log X} = \frac{50}{C \log|\Delta_L|} < \frac{1}{(3 + 12c_3c_4)\log|\Delta_L|} \le \frac{1}{3\log|\Delta_L| + 12 c_3 n},
		\]
		which contradicts Lemma~\ref{lem:one-zero} applied to $F = L$ (of degree $n_L = 2n$).
		
		\medskip
		\noindent\textbf{Step 2: Upper bound for the prime-ideal sum.}
		Split the prime ideals of $\mathcal{O}_K$ with $\mathrm{N}(\mathfrak{p}) \le X$ according to the value of $\chi(\mathfrak{p}) \in \{-1, 0, 1\}$:
		\[
		\sum_{\mathrm{N}(\mathfrak{p}) \le X} \frac{\log \mathrm{N}(\mathfrak{p})}{\mathrm{N}(\mathfrak{p})}
		= \sum_{\substack{\mathrm{N}(\mathfrak{p}) \le X \\ \chi(\mathfrak{p}) = -1}} \frac{\log \mathrm{N}(\mathfrak{p})}{\mathrm{N}(\mathfrak{p})}
		+ \sum_{\substack{\mathrm{N}(\mathfrak{p}) \le X \\ \chi(\mathfrak{p}) = 1}} \frac{\log \mathrm{N}(\mathfrak{p})}{\mathrm{N}(\mathfrak{p})}
		+ \sum_{\substack{\mathrm{N}(\mathfrak{p}) \le X \\ \chi(\mathfrak{p}) = 0}} \frac{\log \mathrm{N}(\mathfrak{p})}{\mathrm{N}(\mathfrak{p})}.
		\]
		We bound the three sums separately:
		\begin{itemize}
			\item \emph{Inert primes ($\chi(\mathfrak{p}) = -1$):} By Theorem~\ref{thm:main-LK} with $X = |\Delta_L|^C$,
			\[
			\sum_{\substack{\mathrm{N}(\mathfrak{p}) \le X \\ \chi(\mathfrak{p}) = -1}} \frac{\log \mathrm{N}(\mathfrak{p})}{\mathrm{N}(\mathfrak{p})}
			\le \left(\frac{1}{2} + O\!\left(\frac{1}{C}\right)\right)\log X + O\bigl(n\log(nC)\bigr).
			\]
			\item \emph{Ramified primes ($\chi(\mathfrak{p}) = 0$):} Every ramified prime ideal $\mathfrak{p}$ divides the relative discriminant $\mathfrak{d}_{L/K}$, and $\mathrm{N}(\mathfrak{d}_{L/K}) \le |\Delta_L|$. Since $\mathrm{N}(\mathfrak{p}) \ge 2$,
			\[
			\sum_{\substack{\mathrm{N}(\mathfrak{p}) \le X \\ \chi(\mathfrak{p}) = 0}} \frac{\log \mathrm{N}(\mathfrak{p})}{\mathrm{N}(\mathfrak{p})}
			\le \frac{1}{2} \sum_{\mathfrak{p} \mid \mathfrak{d}_{L/K}} \log \mathrm{N}(\mathfrak{p})
			\le \frac{1}{2}\log|\Delta_L|
			= \frac{1}{2C}\log X.
			\]
			\item \emph{Split primes ($\chi(\mathfrak{p}) = 1$):} Since $\zeta_L(s) = \zeta_K(s) L(s, \chi)$, taking logarithmic derivatives gives, for $\operatorname{Re}(s) > 1$,
			\[
			-\frac{\zeta_L'}{\zeta_L}(s)
			= \sum_{\mathfrak{p}} \sum_{\nu \ge 1} \frac{\bigl(1 + \chi(\mathfrak{p})^\nu\bigr)\log \mathrm{N}(\mathfrak{p})}{\mathrm{N}(\mathfrak{p})^{\nu s}},
			\]
			in which every term is non-negative for real $s$. Taking $s = 1 + a$ with $a := \frac{1}{\log X}$, we have $\mathrm{N}(\mathfrak{p})^{-a} \ge e^{-1}$ for all $\mathrm{N}(\mathfrak{p}) \le X$, so
			\[
			\sum_{\substack{\mathrm{N}(\mathfrak{p}) \le X \\ \chi(\mathfrak{p}) = 1}} \frac{\log \mathrm{N}(\mathfrak{p})}{\mathrm{N}(\mathfrak{p})}
			\le \frac{e}{2}\left(-\frac{\zeta_L'}{\zeta_L}(1 + a)\right).
			\]
			Since $\beta = 1 - \eta$ is a zero of $\zeta_L(s)$, dropping all other zeros in~\eqref{eq:hadamard-dedekind} for $F = L$ yields
			\begin{align*}
				-\frac{\zeta_L'}{\zeta_L}(1 + a)
				&\le \frac{1}{a} - \frac{1}{a + \eta} + \frac{1}{2}\log|\Delta_L| + O(n)\\
				&\le \frac{\eta}{a^2} + \frac{1}{2C}\log X + O(n)\\
				&\le \left(c_1 + \frac{1}{2C}\right)\log X + O(n).
			\end{align*}
		\end{itemize}
		Combining the three estimates gives
		\begin{equation}\label{eq:prime-sum-upper}
			\sum_{\mathrm{N}(\mathfrak{p}) \le X} \frac{\log \mathrm{N}(\mathfrak{p})}{\mathrm{N}(\mathfrak{p})}
			\le \left(\frac{1}{2} + \frac{e}{2}c_1 + O\!\left(\frac{1}{C}\right)\right)\log X + O\bigl(n\log(nC)\bigr).
		\end{equation}
		
		\medskip
		\noindent\textbf{Step 3: Lower bound from $\zeta_K(s)$.}
		Let $\Lambda_K$ denote the von Mangoldt function of $K$, that is, $\Lambda_K(\mathfrak{a}) = \log \mathrm{N}(\mathfrak{p})$ if $\mathfrak{a} = \mathfrak{p}^\nu$ is a power of a prime ideal with $\nu \ge 1$, and $\Lambda_K(\mathfrak{a}) = 0$ otherwise. Set $Y := X^{1/10}$ and $Z := X^{9/10}$ (so $YZ = X$ and $Z/Y = X^{4/5}$), and define the continuous, compactly supported weight
		\[
		W(u) := \frac{1}{\log Y} \int_1^Y \mathbf{1}_{[Y, Z]}(u/t)\,\frac{dt}{t}
		\qquad (u > 0).
		\]
		Then $0 \le W(u) \le 1$ for all $u > 0$, and $W(u) = 0$ outside $[Y, X]$. Since the contribution of prime powers $\mathfrak{p}^\nu$ with $\nu \ge 2$ is at most $n \sum_p \sum_{\nu \ge 2} p^{-\nu}\log p = O(n)$, we have
		\begin{equation}\label{eq:prime-sum-weight}
			\sum_{\mathrm{N}(\mathfrak{p}) \le X} \frac{\log \mathrm{N}(\mathfrak{p})}{\mathrm{N}(\mathfrak{p})}
			\ge \sum_{\mathfrak{a} \subset \mathcal{O}_K} \frac{\Lambda_K(\mathfrak{a})}{\mathrm{N}(\mathfrak{a})} W(\mathrm{N}(\mathfrak{a})) - O(n).
		\end{equation}
		The Mellin transform of $W$ is the entire function
		\[
		\widetilde{W}(w)
		= \int_0^\infty W(u) u^{w-1}\,du
		= \frac{1}{\log Y} \cdot \frac{Y^w - 1}{w} \cdot \frac{Z^w - Y^w}{w}
		\qquad (w \neq 0),
		\]
		with $\widetilde{W}(0) = \log(Z/Y) = \frac{4}{5}\log X$. Since $|Y^w - 1| \le 2$ and $|Z^w - Y^w| \le 2 Y^{\operatorname{Re}(w)}$ when $\operatorname{Re}(w) \le 0$, it satisfies
		\begin{equation}\label{eq:mellin-bound}
			|\widetilde{W}(w)| \le \frac{4 Y^{\operatorname{Re}(w)}}{|w|^2 \log Y}
			\qquad \text{for all } w \in \mathbb{C} \setminus \{0\} \text{ with } \operatorname{Re}(w) \le 0.
		\end{equation}
		By Mellin inversion,
		\[
		\sum_{\mathfrak{a}} \frac{\Lambda_K(\mathfrak{a})}{\mathrm{N}(\mathfrak{a})} W(\mathrm{N}(\mathfrak{a}))
		= \frac{1}{2\pi i} \int_{(2)} \left(-\frac{\zeta_K'}{\zeta_K}(1 + w)\right) \widetilde{W}(w)\,dw.
		\]
		We shift the line of integration to $\operatorname{Re}(w) = -\frac{3}{2}$. Using standard horizontal contour bounds for $\zeta_K'/\zeta_K$ and the decay $|\widetilde{W}(w)| \ll_X |w|^{-2}$, the horizontal segments vanish at infinity. Inside the strip $-\frac{3}{2} < \operatorname{Re}(w) < 2$, the integrand has poles at $w = 0$ (residue $\widetilde{W}(0) = \frac{4}{5}\log X$), at $w = \rho - 1$ for each nontrivial zero $\rho = \beta_\rho + i\gamma$ of $\zeta_K(s)$ (residue $-\widetilde{W}(\rho - 1)$), and at $w = -1$ from the trivial zero of $\zeta_K(s)$ at $s = 0$ of order $r_1(K) + r_2(K) - 1 < n$ (residue $O(n Y^{-1}/\log Y) = O(n)$). On the vertical line $\operatorname{Re}(w) = -\frac{3}{2}$, the functional equation of $\zeta_K(s)$ yields $|\frac{\zeta_K'}{\zeta_K}(-\frac{1}{2} + it)| \ll \log|\Delta_K| + n\log(|t| + 2)$, so by~\eqref{eq:mellin-bound} the remaining integral is $O\bigl(Y^{-3/2}(\log|\Delta_K| + n)/\log Y\bigr) = O(1)$; here we use that $\log|\Delta_K| + n \ll \log|\Delta_L| \ll \log Y$, by $|\Delta_K| \le |\Delta_L|^{1/2}$ and~\eqref{eq:minkowski-disc}. Hence
		\begin{equation}\label{eq:explicit-weight}
			\sum_{\mathfrak{a}} \frac{\Lambda_K(\mathfrak{a})}{\mathrm{N}(\mathfrak{a})} W(\mathrm{N}(\mathfrak{a}))
			= \frac{4}{5}\log X - \sum_{\rho} \widetilde{W}(\rho - 1) + O(n).
		\end{equation}
		
		To bound $\sum_\rho |\widetilde{W}(\rho - 1)|$, recall from the zero-free region for $\zeta_K(s)$ (see~\cite[Lemma~3]{stark1974} and~\cite[Lemmas~8.1 and~8.2]{lagarias1977}) that there exists an absolute constant $c_2 \in (0, \frac{1}{4}]$ such that every nontrivial zero $\rho = \beta_\rho + i\gamma$ of $\zeta_K(s)$ with $|\gamma| \le 1$, except at most one simple real zero $\beta_0$, satisfies
		\[
		1 - \beta_\rho \ge \delta_0 := \frac{c_2}{\log|\Delta_K| + n\log 3}.
		\]
		We bound the three classes of zeros via~\eqref{eq:mellin-bound}:
		\begin{itemize}
			\item \emph{Possible exceptional real zero $\beta_0$:} By Step~1, $\eta_0 := 1 - \beta_0 > {50}/{\log X}$, so $\eta_0 \log Y \ge 5$, and~\eqref{eq:mellin-bound} gives
			\[
			|\widetilde{W}(\beta_0 - 1)|
			\le \frac{4 Y^{-\eta_0}}{\eta_0^2 \log Y}
			= \frac{4 e^{-\eta_0 \log Y}}{(\eta_0 \log Y)^2}\log Y
			\le \frac{4 e^{-5}}{250}\log X
			< 10^{-3}\log X.
			\]
			\item \emph{Other zeros with $|\gamma| \le 1$:} Applying~\eqref{eq:hadamard-dedekind} to $F = K$ at $s = 1 + \delta_0$ (and noting $-\frac{\zeta_K'}{\zeta_K}(s) \ge 0$) gives
			\[
			\sum_{\rho} \operatorname{Re}\!\left(\frac{1}{1 + \delta_0 - \rho}\right)
			\le \frac{1}{\delta_0} + \frac{1}{2}\log|\Delta_K| + O(n)
			\ll \frac{1}{\delta_0}.
			\]
			For every zero with $1 - \beta_\rho \ge \delta_0$, we have $\delta_0 + (1 - \beta_\rho) \le 2(1 - \beta_\rho)$, so
			\[
			\operatorname{Re}\!\left(\frac{1}{1 + \delta_0 - \rho}\right)
			= \frac{\delta_0 + (1 - \beta_\rho)}{(\delta_0 + 1 - \beta_\rho)^2 + \gamma^2}
			\ge \frac{1 - \beta_\rho}{4(1 - \beta_\rho)^2 + \gamma^2}
			\ge \frac{\delta_0}{4|\rho - 1|^2}.
			\]
			Summing over all zeros with $|\gamma| \le 1$ and $\rho \neq \beta_0$ yields $\sum_{|\gamma| \le 1,\, \rho \neq \beta_0} |\rho - 1|^{-2} \ll \delta_0^{-2}$. Since $\log|\Delta_K| \le \frac{1}{2}\log|\Delta_L|$ and $n \le c_4\log|\Delta_L|$, we have $\delta_0^{-1} \ll \log|\Delta_L| = C^{-1}\log X$ and $U := \delta_0 \log Y \gg C \ge C_0$. Thus
			\[
			\sum_{\substack{|\gamma| \le 1 \\ \rho \neq \beta_0}} |\widetilde{W}(\rho - 1)|
			\ll \frac{e^{-\delta_0 \log Y}}{\delta_0^2 \log Y}
			= \frac{e^{-U}}{U} \cdot \frac{1}{\delta_0}
			\ll \frac{1}{C}\log X.
			\]
			\item \emph{Zeros with $|\gamma| > 1$:} For $|\gamma| > 1$ and $0 < \beta_\rho < 1$, we have 
			\begin{align*}
				\operatorname{Re}((2 - \rho)^{-1}) &= \frac{2-\beta_\rho}{(2-\beta_\rho)^2 + \gamma^2} \ge \frac{1}{5|\rho - 1|^2}.
			\end{align*}
			Applying~\eqref{eq:hadamard-dedekind} to $F = K$ at $s = 2$ gives $\sum_{|\gamma| > 1} |\rho - 1|^{-2} \ll \log|\Delta_K| + n$. Using $Y^{\beta_\rho - 1} \le 1$ in~\eqref{eq:mellin-bound},
			\[
			\sum_{|\gamma| > 1} |\widetilde{W}(\rho - 1)|
			\ll \frac{\log|\Delta_K| + n}{\log Y}
			\ll \frac{1}{C} + \frac{n}{\log X}
			= O(1).
			\]
		\end{itemize}
		Substituting these three bounds into~\eqref{eq:explicit-weight} and~\eqref{eq:prime-sum-weight} yields
		\begin{equation}\label{eq:prime-sum-lower}
			\sum_{\mathrm{N}(\mathfrak{p}) \le X} \frac{\log \mathrm{N}(\mathfrak{p})}{\mathrm{N}(\mathfrak{p})}
			\ge \left(\frac{4}{5} - 10^{-3} - O\!\left(\frac{1}{C}\right)\right)\log X - O(n).
		\end{equation}
		
		\medskip
		\noindent\textbf{Step 4: Contradiction.}
		The coefficients of $\log X$ in the main terms of~\eqref{eq:prime-sum-upper} and~\eqref{eq:prime-sum-lower} are $\frac{1}{2} + \frac{e}{2}c_1 = 0.5 + 0.05e < 0.636$ and $\frac{4}{5} - 10^{-3} = 0.799$, which differ by more than $0.16$. All remaining terms in these two bounds are of the form $O(\frac{1}{C}\log X)$, $O(n\log(nC))$ or $O(n)$, with absolute implied constants; let $A \ge 1$ be the sum of these constants. Since $nC \ge 16$, we have $n \le n\log(nC)$, and by~\eqref{eq:logX-large} we have $n\log(nC) \le C_0^{-1}\log X$. As $C \ge C_0$, all the remaining terms together are therefore at most $3A\, C_0^{-1}\log X$. Choosing $C_0 > 20A$, in addition to the lower bound imposed at the start of the proof, we obtain $0.799\log X \le 0.636\log X + 0.15\log X$, a contradiction. Thus $L(s, \chi)$ has no real zero in $\bigl[1 - \frac{c_1}{\log X},\, 1\bigr) = \bigl[1 - \frac{1}{10\,C\log|\Delta_L|},\, 1\bigr)$.

	\end{proof}
	
	\begin{proof}[Proof of Corollary~\ref{cor:uniform}]
		Let $C_0$ be the constant of Theorem~\ref{thm:exclusion-LK}.
		
		(2) Put $A_0 := 1 + \log C_0/\log 2$, and suppose that $\log|\Delta_L| \ge A_0\, n\log(2n)$. Since $\log(2n) \ge \log 2$, we have
		$	A_0 \log(2n) \ge \log(2n) + \log C_0 \ge \log(nC_0)$ and therefore  $C_0\log|\Delta_L| \ge C_0\, n\log(nC_0)$.
		Theorem~\ref{thm:exclusion-LK} with $C = C_0$ then shows that $L(s, \chi_{L/K})$ has no real zero in $\bigl[1 - \frac{1}{10\,C_0\log|\Delta_L|},\, 1\bigr)$.
		
		(1) We apply Theorem~\ref{thm:exclusion-LK} with $C = C_0 n$. Its hypothesis then reads	
		$	C_0\, n\log|\Delta_L| \ge C_0\, n\log(C_0 n^2),$ that is, $ |\Delta_L| \ge C_0 n^2$;	
		whenever this holds, $L(s, \chi_{L/K})$ has no real zero in  the interval
		\[
		\bigl[1 - \frac{1}{10\,C_0\, n\log|\Delta_L|},\, 1\bigr).
		\]
		
		Suppose now that $|\Delta_L| < C_0 n^2$. Since $2n \le c_4\log|\Delta_L|$ by~\eqref{eq:minkowski-disc}, this forces $|\Delta_L| < C_0 c_4^2 (\log|\Delta_L|)^2$, so that $|\Delta_L|$, and with it the degree $2n$, is bounded by an absolute constant. By the Hermite--Minkowski theorem there are only finitely many such fields $L$, and each of them has only finitely many subfields $K$ with $[L:K] = 2$. For each of the finitely many resulting pairs $(K, L)$, the entire function $L(s, \chi_{L/K})$ does not vanish at $s = 1$ and has only finitely many zeros in $[\frac{1}{2}, 1]$. Hence there is an absolute constant $c' > 0$ such that, for these pairs, $L(s, \chi_{L/K})$ has no real zero in $\bigl[1 - \frac{c'}{n\log|\Delta_L|},\, 1\bigr)$.
		
		Both assertions therefore hold with $c := \min\bigl(\frac{1}{10\,C_0},\, c'\bigr)$.
	\end{proof}
	
	As an illustration, we record the consequence for towers of quadratic extensions; by Remark~\ref{rem:stark}, Stark's theorem gives a stronger statement, with $[K_m:\mathbb{Q}]$ replaced by an absolute constant.
	
	\begin{corollary}\label{cor:towers}
		Let $c$ be the constant of {\em Corollary~\ref{cor:uniform}}. For every tower of quadratic extensions $\mathbb{Q} = K_0 \subset K_1 \subset \dots \subset K_m$ with $m \ge 1$, the Dedekind zeta function $\zeta_{K_m}(s)$ has no real zero in
		\[
		\left[1 - \frac{2c}{[K_m:\mathbb{Q}]\,\log|\Delta_{K_m}|},\, 1\right).
		\]
	\end{corollary}
	
	\begin{proof}
		We have $\zeta_{K_m}(s) = \zeta(s) \prod_{i=1}^{m} L(s, \chi_{K_i/K_{i-1}})$, and $\zeta(s)$ has no real zero in $(0, 1)$. Let $1 \le i \le m$. By Corollary~\ref{cor:uniform}(1), applied to $K_i/K_{i-1}$ with $n = [K_{i-1}:\mathbb{Q}] = 2^{i-1}$, the factor $L(s, \chi_{K_i/K_{i-1}})$ has no real zero in $\bigl[1 - \frac{c}{2^{i-1}\log|\Delta_{K_i}|},\, 1\bigr)$. Since $|\Delta_{K_{j+1}}| \ge |\Delta_{K_j}|^2$ for every $j$, we have $\log|\Delta_{K_i}| \le 2^{i-m}\log|\Delta_{K_m}|$, and hence
		\[
		\frac{c}{2^{i-1}\log|\Delta_{K_i}|} \ge \frac{2^{m-2i+1}\, c}{\log|\Delta_{K_m}|} \ge \frac{2^{1-m}\, c}{\log|\Delta_{K_m}|} = \frac{2c}{[K_m:\mathbb{Q}]\,\log|\Delta_{K_m}|}. \qedhere
		\]
	\end{proof}
	
	\vspace{1cm}
	
	\noindent
	\textbf{Acknowledgement.} 
	The overall project and its algebraic framework are due to the author. An initial draft was prepared by Gemini from the author's prompt, which included \cite{green2026siegel,mawia2026siegel,banks2026basefield}. Several of the arguments in the present version, including the choice of evaluation points adapted to the successive minima and the use of Stark's lemma to remove any hypothesis on $\zeta_K(s)$, were developed in sessions with Claude (Anthropic). The author has checked all the arguments by hand and takes full responsibility for the contents of this paper.  It is hoped that this will give a different perspective towards understanding the phenomenon of Landau--Siegel zeros.

\end{document}